\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,fancyhdr,xcolor}
\definecolor{ink}{RGB}{23,49,81}
\definecolor{teal}{RGB}{8,100,106}
\newcommand{\sub}[1]{\par\medskip{\color{teal}\bfseries\sffamily #1}\par}
\newcommand{\sectitle}[1]{{\color{ink}\LARGE\bfseries #1\par}\medskip}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,d}
\begin{document}
\pdfdest name {sec1} xyz\pdfoutline goto name {sec1} {1  Title and question}
{\color{teal}\small\sffamily HARMONIC ANALYSIS \quad / \quad PREPRINT}\par
\vspace{5mm}
{\color{ink}\LARGE\bfseries One-sided sampling of two spectral bands\\[3pt]
with a fixed phase and a nonnegative weight\par}
\medskip
{\large Atsuo Sadahiro}\quad {\small ORCID 0009-0007-0245-0426}

\sub{Abstract}
We study samples on a half-lattice of spacing $h$ for two spectral bands with a fixed Hermitian analytic response $H$ and a smooth nonnegative weight with positive band edges $0<A<B$. Write $S=A+B$, $W=B-A$ and $q=2\pi/h$. Suppose that $H(x)/H(x-S)$ lies on no fixed line through the origin on any open interval where it is defined. Then the samples avoid exponential decay for every offset and every admissible weight if and only if $W+\operatorname{dist}(S,q\mathbb{Z})\le q$. When this inequality fails, each prescribed offset admits a weight positive throughout the band interior for which all sufficiently late samples vanish. We also classify resonant cancellation without the phase assumption. When $S$ is an integer multiple of $q$ and $W\le q$, exponential decay for a fixed weight forces all samples on the full lattice to vanish. We verify the phase assumption for Mellin transforms arising in a determinant integral.

\sub{1 \quad The question}
For $0<A<B$, let $v\in C_c^\infty((0,\infty))$ be nonnegative with extreme support points $A,B$. We allow gaps inside its support interval. Let $H$ be holomorphic and not identically zero on a connected strip containing $\R$. Define
\[
 F(x)=iH(x)v(|x|)/x,\quad F(0)=0,\qquad
 f(u)=\frac1{2\pi}\int_\R F(x)e^{iux}\dd x.
\]
For $h>0$, $t\in\R$, say that the lattice detects $v$ if $f(t+nh)$ is not $O(e^{-cn})$ as $n\to+\infty$ for any $c>0$. Equivalently,
\[
 E(t)=\limsup_{n\to\infty}
 \frac{\log(1+e^{(t+nh)/2}|f(t+nh)|)}{t+nh}=\tfrac12.
\]
Indeed $f$ is Schwartz, and a strict decrease of the exponent is equivalent to an exponential bound on this tail.

\sub{Guide}
The criterion and examples are on page 2. Pages 3--4 prove detection and pages 5--6 construct the exceptional weight. Pages 7--8 verify the phase condition and give the application. Pages 9--10 address resonance for Hermitian responses, including the fixed-weight test. The sampling arguments are independent of the estimates for the original group integral.
\clearpage\pdfdest name {sec2} xyz\pdfoutline goto name {sec2} {2  The exact criterion}\sectitle{2 \quad The exact criterion}
Put $S=A+B$, $d=\operatorname{dist}(S,q\Z)$ and $W=B-A$. Use the following condition only at the single shift $S$.
\[
 \text{On no open real interval is } H(x)/H(x-S)
 \text{ confined to a fixed line through zero.}\tag{P}
\]
Ratios are considered where defined. For the converse we assume the symmetry $H(-x)=\overline{H(x)}$ on $\R$.

\sub{Theorem 1}
Fix $H,A,B,h,t$ as above. Under (P), if $W+d\le q$, the lattice detects every admissible $v$. If $W+d>q$ and the symmetry holds, there is an admissible $v$ positive on $(A,B)$ with $f(t+nh)=0$ for all sufficiently large $n$. This construction uses only the symmetry and analyticity assumptions on $H$.

Thus, under both assumptions, the existence of a weight giving an exponentially small tail is equivalent to the existence of a possibly different weight giving an eventually zero tail. The weight may depend on $t$.

In fact, when $S\notin q\Z$, the guarantee holds without (P). Two terms on the same side of a projected endpoint would require the two starting points or the two ending points to coincide modulo $q$, forcing $S\in q\Z$.
\sub{Theorem 2}
Under (P), if $v$ is real analytic on $(A,B)$, every spacing and offset detects $v$. Still under (P), for arbitrary admissible $v$ and $q\ge W$, any two offsets distinct modulo $h$ include a detecting offset.

\sub{Geometry and examples}
Project $(A,B)$ and $(-B,-A)$ onto $\R/q\Z$. For $W<q$ their centers divide the circle into lengths $d,q-d$ (including coincident centers). The open arcs cover precisely when $W>q-d$. For $W=q$ each misses one point and these points coincide exactly when $d=0$. For $W>q$ each covers the circle.
\[
\begin{array}{c|c|c|l}
[A,B]&q&W+d&\text{Conclusion under both assumptions}\\\hline
{[5,7]}&3&2&\text{Detection despite coincident arcs}\\
{[4,6]}&3&3&\text{Detection at a contact}\\
{[1,3]}&2&2&\text{Detection at four coincident endpoints}\\
{[5/4,13/4]}&2&3&\text{A prescribed tail can vanish}
\end{array}
\]
As $d\le q/2$, the width alone guarantees detection for $q\ge2W$. For $W<q<2W$, choosing $S$ a sufficiently large half-odd-integer multiple of $q$ gives $d=q/2$ and a counterexample for symmetric $H$. The constant is sharp. For $m$ equally spaced offsets $t+jh/m$, $0\le j<m$, the same criterion with $mq$ is exact for joint detection, by interlacing the sequences.
\clearpage\pdfdest name {sec3} xyz\pdfoutline goto name {sec3} {3  Boundary values at a band edge}\sectitle{3 \quad Boundary values at a band edge}
For any offset define the boundary series below on the real axis. For a failing offset its sum
\[
 D_t(z)=h\sum_{n\in\Z} f(t+nh)e^{-inhz}
\]
extends holomorphically to $0<\Im z<\eta$ for some $\eta>0$, with all derivatives continuous up to the real axis. This follows by exponential decay for $n>0$ and rapid decay for $n<0$. Fourier inversion gives the boundary values
\[
 D_t(x)=\sum_{j\in\Z}e^{it(x+jq)}F(x+jq). \tag{1}
\]
Indeed the coefficient at frequency $-nh$ of the right side is $2\pi f(t+nh)/q$. At a projected endpoint, each term coming from an endpoint is flat, meaning that all derivatives vanish there. On either side at most two such terms occur.

\sub{Boundary lemma}
Let $G$ be holomorphic in an upper half-disc, smooth up to the diameter and flat at its center $0$. On each half of the diameter suppose its boundary value is a sum of at most two terms, each a nontrivial analytic coefficient times a nonnegative amplitude. The coefficients extend holomorphically through zero. If two terms occur on a side, suppose their ratio is not real on any interval. Then no amplitude can be positive arbitrarily close to zero on its side.

\sub{Proof}
On a side with two terms $a u+b v$, arrange that $v$ is the amplitude to be tested. Choose a real analytic phase $\alpha$ so that $e^{-i\alpha}a$ is real. Factor out a power of the real coordinate before taking a local logarithm. Since $\Im(\bar a b)$ is real analytic and not identically zero, its sign is strict and constant on a sufficiently short open half-interval. Adding $\pi$ if needed makes $\Im(e^{-i\alpha}b)>0$. Rotate a lone coefficient to the positive imaginary axis. Use zero phase on an empty side.

Extend the right and left phases $\alpha_+,\alpha_-$ holomorphically near zero, and use $0<\arg z<\pi$ to set
\[
 T(z)=\exp\left(-i\alpha_+(z)
 -\frac{\alpha_-(z)-\alpha_+(z)}{\pi}\log z\right).
\]
On each side the argument is $-\alpha_\pm$ modulo $2\pi$. The modulus grows at most polynomially in $1/|z|$. Taylor estimates along radial segments show that $J=TG$ vanishes faster than any power in the closed upper half-disc near zero. On the diameter $\Im J\ge0$, with strict positivity wherever the tested amplitude is positive.
\clearpage\pdfdest name {sec4} xyz\pdfoutline goto name {sec4} {4  Detection and the critical case}\sectitle{4 \quad Detection and the critical case}
Integrate $J(z)z^{-2N}$ around an upper half-annulus, taking the inner radius to zero for each fixed positive integer $N$. Continuity allows the diameter integrals as limits from within. For fixed sufficiently small outer radius $r$,
\[
 0\le\int_{-r}^r \Im J(s)|s|^{-2N}\dd s
 \le\pi r^{1-2N}\sup_{|z|=r,\,\Im z\ge0}|J(z)|.
\]
A positive value at $0<|s|<r/2$ gives a closed subinterval there with integral of $\Im J$ equal to some $c>0$. Its contribution is at least $c(2/r)^{2N}$, a contradiction as $N\to\infty$. This proves the lemma. The sign-based uniqueness step also falls within the boundary theory of Baouendi and Rothschild [1].

\sub{Proof of the guarantee in Theorem 1}
If the open arcs fail to cover, choose a projected endpoint outside both open arcs. Such an endpoint occurs on the boundary of their union. In a small neighborhood only endpoint terms occur. To the right the possible starting frequencies are $A,-B$, and to the left the possible ending frequencies are $B,-A$. Each pair differs by $S$. The ratio of the two coefficients in (1) is a nonvanishing real factor times a constant phase times $H(y)/H(y-S)$ away from isolated zeros. Thus (P) gives the boundary lemma's hypothesis. At least one amplitude is positive arbitrarily close to the endpoint, so failure is impossible. This includes $q=W,d=0$.

\sub{Proof of Theorem 2}
With interior analyticity, subtract the local holomorphic extensions of all interior terms at any projected endpoint. The remainder is flat there and the same lemma applies, regardless of the number of interior terms.

For the second assertion only the open cover case needs attention. Near $x=A$ and $q\ge W$, exactly one negative frequency is interior, with index $l<0$. In $e^{-it_j x}D_{t_j}(x)$ its coefficient is $z_j^l$, $z_j=e^{it_jq}$. For two failing offsets combine the expressions with factors $z_2^l,-z_1^l$ to cancel it. The surviving candidates have index 0 on the right and, if $q=W$, index 1 on the left. If $q=W$, both coefficients cannot vanish since $z_1\ne z_2$. If $q>W$, repeat at $B$ if necessary. The interior indices at $A,B$ are consecutive since their negatives times $q$ lie strictly in $(2A,S)$ and $(S,2B)$, respectively, and $2W<2q$. Thus the ratio $z_1/z_2$ cannot have both powers equal to one. A surviving endpoint term contradicts the lemma.
\clearpage\pdfdest name {sec5} xyz\pdfoutline goto name {sec5} {5  Constructing an exceptional weight}\sectitle{5 \quad Constructing an exceptional weight}
Assume $W+d>q$ and $H(-x)=\overline{H(x)}$. The two open bands project onto the entire circle. We first arrange that their periodized sum has only finitely many zeros, all of finite order. We then remove these zeros algebraically before modifying the weight by a positive periodic factor.

\sub{An analytic seed inside the band}
Fix the offset $t$. For a real parameter $\lambda$ use
\[
 v_0(p)=\exp\left(\lambda p-\frac{1}{(p-A)(B-p)}\right)
 \quad(A<p<B)
\]
and extend by zero. This gives a smooth admissible weight. Write $F_0$ for its spectrum and $D_0$ for the right side of (1) with $F_0$ at the fixed offset $t$. Here the subscript denotes the seed.

For each projected endpoint choose a lift $e$ and put
\[
 I_e=\{j\in\Z:A<|e+jq|<B\}.
\]
This finite set is nonempty by the open cover. The sum over $I_e$ is real analytic in a neighborhood of $e$. The other terms are flat there at $e$. Choose $x_e$ sufficiently close to $e$ so that the numbers $p_j=|x_e+jq|$, $j\in I_e$, are distinct and interior, and all $H(x_e+jq)$ are nonzero. Only finitely many points must be avoided locally. The interior sum at $x_e$ is
\[
 \sum_{j\in I_e} a_j e^{\lambda p_j}
\]
with nonzero complex $a_j$ independent of $\lambda$. The largest $p_j$ dominates for large positive $\lambda$. There are at most four projected endpoints, so one $\lambda$ works for all.

\sub{Why zeros cannot accumulate}
At each endpoint the analytic interior sum has a nonzero Taylor coefficient of finite order. The remaining flat terms leave the first such coefficient unchanged. Hence each endpoint either is not a zero or is an isolated zero of finite order. Between projected endpoints the entire sum is real analytic. It cannot vanish on any such component because all derivatives would then vanish at a bordering endpoint. Compactness now gives finitely many zeros, all of finite order. This argument allows zeros of $H$ inside the band and offsets that force cancellation at a point.
\clearpage\pdfdest name {sec6} xyz\pdfoutline goto name {sec6} {6  Removing one Fourier tail}\sectitle{6 \quad Removing one Fourier tail}
Write $\theta=h x$ and $D(\theta)=D_0(\theta/h)$. Since $F_0(-x)=\overline{F_0(x)}$, we have $D(-\theta)=\overline{D(\theta)}$. Let the zeros modulo $2\pi$ be $\theta_j$ of orders $m_j$ and form
\[
 P(z)=\prod_j(z-e^{i\theta_j})^{m_j},\qquad
 R(\theta)=D(\theta)/P(e^{i\theta}).
\]
The empty product is one. Conjugate zeros have matching orders, so $P$ has real coefficients. Taylor's integral remainder gives smooth division by $(\theta-\theta_j)^{m_j}$ near each zero. Consequently $R$ is smooth, nowhere zero and conjugate symmetric.

\sub{Preserving the sign of the weight}
Let $\epsilon=\operatorname{sign}R(0)$. Lift the argument of $\epsilon R/|R|$ continuously from zero. Symmetry makes the lift odd. Subtracting its winding term $k\theta$ leaves a smooth odd real periodic function $\psi$. Thus
\[
 R=\epsilon |R|e^{ik\theta+i\psi},\qquad
 \psi=\sum_j c_j e^{ij\theta},\qquad
 L=2i\sum_{j>0} c_j e^{ij\theta}.
\]
This is a scalar Fourier splitting, related to Wiener--Hopf factorization [6]. The coefficients decay rapidly. Since $c_0=0$ and $c_{-j}=\bar c_j=-c_j$, $\Im L=\psi$ and $\Re L$ is even. Define
\[
 U(\theta)=\frac{\exp(\Re L(\theta))}{|R(\theta)|},
 \qquad v(p)=v_0(p)U(hp).
\]
The multiplier is smooth, positive, even and periodic. In particular the new weight is positive on $(A,B)$ and has the same edges. For either sign of $x+jq$, the multiplier is $U(h|x+jq|)=U(hx)$. Hence the new sum in (1) is
\[
 U(\theta)D(\theta)=\epsilon P(e^{i\theta}) e^{ik\theta}\exp L(\theta).
\]
Absolute convergence of the Fourier series shows that the exponential has constant coefficient one and no negative modes. The smallest degree on the right is $k$, with coefficient $\epsilon P(0)\ne0$. On the left degree $-n$ has coefficient $h f(t+nh)$. Thus $f(t+nh)=0$ for $n>-k$, while $h f(t-kh)=\epsilon P(0)$. This proves the construction in Theorem 1.
\clearpage\pdfdest name {sec7} xyz\pdfoutline goto name {sec7} {7  The Mellin response}\sectitle{7 \quad The Mellin response}
We verify (P) for the kernel of [4]. Let $w$ be nonnegative, nonzero, smooth and compactly supported in $(0,\infty)$. Set $P_*=\max\supp w$ and
\[
 d\mu(p)=4\pi w(p)|\Gamma(1+ip)|^{-2}dp,\qquad
 C(x,y)=\int K_{ip}(x)K_{ip}(y)\dd\mu(p).
\]
Let $M$ be smooth, compactly supported on $[0,\infty)$, constant near zero and not identically zero. For $\delta=-iz$ define
\[
 H(z)=\tfrac12 U_M(\delta)V(\delta),\quad
 U_M(\delta)=\int_0^\infty M(s)s^{-1/2-\delta}\dd s,
\]
\[
 V(\delta)=\int_0^\infty y^{1+\delta}J(y)\dd y,\qquad
 J(y)=\int_0^\infty x^{3/2}C(x,y)^3\dd x.
\]
Initially $-2<\Re\delta<1/2$, by $|K_{ip}|\le K_0$ [3]. Real $M$ gives the required symmetry. Splitting at a small positive radius continues $U_M$ meromorphically with at most a simple pole at $1/2$. It is nontrivial by Fourier uniqueness in $\log s$. Moreover $V(1/2)>0$: it is the integral against $\mu^{\otimes3}$ of the square of
\[
 \int_0^\infty x^{3/2}\prod_{j=1}^3 K_{ip_j}(x)\dd x.
\]
This real analytic function is positive at the origin and cannot vanish on a cube where the density is positive. For analyticity use domination by $K_{1/4}(x)^3$ times the power of $x$ when $|\Im p_j|<1/4$.

\sub{A nonzero jump}
By [3, 10.25.2 and 10.27.4], with $(a)_j$ the rising factorial,
\[
 K_{ip}(y)=\sum_{\sigma=\pm1}\sum_{j\ge0}
 \frac{\Gamma(-i\sigma p)2^{-i\sigma p} y^{2j+i\sigma p}}
 {2\cdot4^j j!(1+i\sigma p)_j}.
\]
The coefficients are bounded by $C_0 4^{-j}/(j!)^2$ uniformly on the support of $w$. Cubing and grouping by $N=\sum j_i$ and $u=\sum\sigma_i p_i$ gives
\[
 J(y)=\sum_{N\ge0} y^{2N}\int_{-3P_*}^{3P_*} d_N(u)y^{iu}\dd u .
\]
\clearpage\pdfdest name {sec8} xyz\pdfoutline goto name {sec8} {8  Excluding a constant phase ratio}\sectitle{8 \quad Excluding a constant phase ratio}
The densities $d_N$ are smooth by solving for $p_3$ in the signed sum and integrating the smooth compactly supported coefficients over $p_1,p_2$. The bound on the series and integrability of $x^{3/2}K_0(x)^3$ give $\sum_N\|d_N\|_1Y^{2N}<\infty$ for every finite $Y>0$. At least one density is nonzero, since otherwise $J$ would vanish and $V(1/2)>0$ would fail. Splitting at $y=1$ gives
\[
 V(\delta)=V_{\ge1}(\delta)+
 \sum_{N\ge0}\int_{-3P_*}^{3P_*}
 \frac{d_N(u)}{2+2N+\delta+iu}\dd u .
\]
The first term is entire by exponential decay. The sum converges locally uniformly off the indicated horizontal cuts in the $z$ plane. Across $z=x-i(2+2N)$ the upper minus lower jump of $V(-iz)$ is $2\pi d_N(x)$: subtracting denominators gives the kernel $2\varepsilon/(\varepsilon^2+(u-x)^2)$. Individual limits exist by smoothness. Thus $H$ has a nonzero jump on an open segment, avoiding isolated zeros of $U_M$.

\sub{Translation}
Put $H^\#(z)=\overline{H(\bar z)}$. Failure of (P) implies by reflection of the ratio and the identity theorem that $H/H^\#$ equals its translate by $S$ times a constant $c$ of modulus one. Iterating as a meromorphic identity gives
\[
 H(z)H^\#(z-lS)=c^l H^\#(z)H(z-lS).
\]
Choose an integer $l$ with $lS>6P_*$. The original and translated cut families are disjoint. Their complement is connected since only finitely many segments occur in any bounded height range and one may go around their ends. Continue the identity there. Across the chosen lower cut only $H(z)$ jumps, forcing $H^\#(z-lS)$ to vanish on an interval. This is impossible. Thus (P) holds at every positive shift.

\sub{Application}
For fixed real $\gamma\ne0$ and a nonzero two-family directional average $M$ of [4, Section 2], set $v=v_4$. Substituting $x=s/b^2$, $y=se^u$ in the transform of $K_\varphi(u)$ gives the product on page 7, with $db/b$ contributing the factor $1/2$ after reversing limits. Since $\widehat G(x)=\pi v_4(|x|)/(ix)$, $-C_\gamma\widehat K_\varphi\widehat G=\pi C_\gamma F$. The explicit term at radius $e^u$ is $\pi C_\gamma e^{u/2}f(u)$ in our normalization. For a nonzero trace evaluation, [4, Theorem II] transfers the exponent to the integral or its window difference at $Q\ge R^{13/20}, L\ge\sqrt R$. For real $M$ the symmetry needed for the construction holds. Along a constructed zero tail the integral tends to its finite part, and a window difference tends to zero.
\clearpage\pdfdest name {sec9} xyz\pdfoutline goto name {sec9} {9  The exceptional phase at resonance}\sectitle{9 \quad The exceptional phase at resonance}
\sub{Theorem 3 \quad Classification without (P)}
Assume only that $H$ is holomorphic as on page 1, is not identically zero and satisfies $H(-x)=\overline{H(x)}$. Fix the offset. An admissible weight with a failing tail exists exactly in either of these cases:
\begin{enumerate}
\item $W+d>q$.
\item $W\le q$, $S=mq$ for a positive integer $m$, and
\[
 B_t(x):=e^{itS}H(x)H(S-x)\in(0,\infty)
 \quad\text{for all } A<x<A+\eta \tag{2}
\]
for some $\eta>0$.
\end{enumerate}
In the second case one can make every sample zero. Gaps in the support of the weight are allowed here. If (2) holds for one offset, it holds for exactly $m$ offsets modulo $h$, spaced by $h/m$.

\sub{Proof}
Theorem 1 and its nonresonant argument leave only $W\le q$ and $S=mq$. For $A<x<B$ put $p=S-x$. Up to the common factor $i$, the two terms in (1) are
\[
 e^{itx}H(x)\frac{v(x)}x
 -e^{-itp}\overline{H(p)}\frac{v(p)}p .
\]
Take a sufficiently short right neighborhood of $A$ with neither response zero. The ratio of the coefficients of the nonnegative amplitudes, including the minus sign, is $-B_t(x)/|H(p)|^2$. By real analyticity, either $\Im B_t$ has a strict sign there or $B_t$ is real with a strict sign. In the first case the boundary lemma rules out failure. If $B_t<0$, the coefficients point in the same direction. Rotate both to the positive imaginary axis and apply the same integral estimate. At $W=q$ the other side of the endpoint uses the pair near $B$, with exactly the same alternatives since $B_t(S-x)=B_t(x)$. At $W<q$ the other side is empty. These boundary arguments use flatness of the sum at the endpoint, where no interior term occurs.

If (2) holds, take a smooth symmetric nonnegative bump $g(x)=g(S-x)$ supported in two short closed edge intervals, positive in their interiors and flat at all four ends. On those intervals set $v(x)=x|H(S-x)|g(x)$ and set it to zero elsewhere. Even a zero at an edge causes no loss of smoothness: the modulus is a one-sided integer power times a smooth nonzero factor. The displayed terms cancel by (2) and symmetry. Thus (1) vanishes everywhere. Finally two successful alignments differ by an offset $\Delta$ satisfying $S\Delta\in2\pi\Z$, proving the count.
\clearpage\pdfdest name {sec10} xyz\pdfoutline goto name {sec10} {10  Testing a fixed weight}\sectitle{10 \quad Testing a fixed weight}
\sub{Corollary 4 \quad Rigidity at resonance}
Assume the symmetry of Theorem 3, $W\le q$ and $S=mq$. For a fixed admissible $v$, failure of detection at $t$ is equivalent to vanishing of all samples $f(t+nh)$, $n\in\Z$. It is also equivalent to the following identity throughout $A<x<B$, where $p=S-x$:
\[
 e^{itS}H(x)\frac{v(x)}{x}=\overline{H(p)}\frac{v(p)}{p}. \tag{3}
\]
Indeed (3) says exactly that the paired sum in (1) vanishes. There are no other terms on the projected band, and the endpoint values vanish by continuity. This proves both equivalences except for the implication from failure to exact vanishing.

\sub{Proof of rigidity}
If $W<q$, the periodic sum vanishes on an open gap. Under failure it extends to the upper strip and hence vanishes identically by reflection and uniqueness. For $W=q$, Theorem 3 forces (2). On each side of the common endpoint the two coefficients therefore lie on one real line, which can vary with position. Choose the phase of the first coefficient separately on each side, removing any power of the local coordinate as on page 3. With $G(z)=D_t(A+z)$, the multiplier $T$ of page 3 makes $TG$ real on the diameter. Both sides use (2), by the symmetry $x\leftrightarrow S-x$ and periodicity. Since $G$ is flat and $T$ grows at most polynomially, $TG$ is continuous and flat at zero. Schwarz reflection across the diameter now gives a holomorphic function with a zero of infinite order. Thus $TG$, and then $D_t$, vanish identically. This proves (3).

\sub{When can the weight be positive everywhere inside?}
Such a failing weight exists exactly when
\[
 R(x)=e^{itS}H(x)/H(x-S)
\]
extends across its interior singularities to a strictly positive real analytic function on $(A,B)$. Necessity follows from (3): the ratio equals $(v(p)/p)/(v(x)/x)$ off the isolated zeros, so any singularity is removable and its limiting value is positive. Conversely $R(p)=1/R(x)$ by symmetry and positivity. For any symmetric smooth bump $g$ positive inside and flat at both ends, put $v(x)=xg(x)/\sqrt{R(x)}$ inside and zero outside. Endpoint zeros and poles give at most algebraic factors, so flatness gives smooth extension. Equation (3) follows.
\clearpage\pdfdest name {sec11} xyz\pdfoutline goto name {sec11} {11  Scope and references}\sectitle{11 \quad Scope and references}
Bandpass sampling theory [5] studies admissible rates as the band moves. Dokuchaev [2] proves one-sided uniqueness for strict oversampling. Malman [7] studies continuous half-line decay and spectral structure. Here the observable is exponential decay on a half-lattice for a fixed transfer function and a variable nonnegative weight. The sign argument uses classical boundary uniqueness [1]. The constructive step uses scalar factorization after removing finite-order zeros. Neither finite-sample stability nor reconstruction follows.

\sub{A sign check}
For $H=1$ and $S=mq$ with $W\le q$, the offsets $t=jh/m$ permit exact cancellation by Theorem 3. Shifting any of these by $h/(2m)$ reverses the sign in (2), forcing detection for every weight. In contrast, the Mellin response on pages 7--8 excludes alignment at every offset.

For $[A,B]=[1,3]$, $q=2$, $t=0$ and $H(x)=(x^2-9/4)^2$, (2) holds but (3) forces $v(5/2)=0$ because $H(3/2)=0$ and $H(5/2)\ne0$. This distinguishes existence with unrestricted interior zeros from existence with strict positivity.

\sub{References}
[1] M. S. Baouendi and L. P. Rothschild. Harmonic functions satisfying weighted sign conditions on the boundary. \emph{Annales de l'Institut Fourier} 43 (1993), 1311--1318. DOI 10.5802/aif.1375.

[2] N. Dokuchaev. On Nyquist-Shannon Theorem with one-sided half of sampling sequence. arXiv:1603.04174.

[3] NIST Digital Library of Mathematical Functions. Sections 10.25, 10.27, 10.30, 10.32 and 10.40. \texttt{https://dlmf.nist.gov/}.

[4] A. Sadahiro. A point-evaluation obstruction to convergence and a finite part for a determinant integral on three copies of $SL(2,\mathbb C)$. Hexagon 2612.05489v1 (2026).\par\texttt{https://hexagonmath.org/2612.05489}

[5] R. G. Vaughan, N. L. Scott and D. R. White. The theory of bandpass sampling. \emph{IEEE Transactions on Signal Processing} 39 (1991), 1973--1984.

[6] E. L. Basor and T. Ehrhardt. On the asymptotics of certain Wiener--Hopf-plus-Hankel determinants. \emph{New York J. Math.} 11 (2005), 171--203. See the discussion preceding Proposition 3.9.

[7] B. Malman. Spectral clumping for functions and distributions decreasing rapidly on a half-line. Author manuscript, \texttt{malman.eu/website/pdfs/NewMain.pdf}.

\sub{AI assistance and verification}
OpenAI ChatGPT generated the mathematical arguments, text and computational checks. Independent review and a full assessment of priority remain open. The numerical checks concern selected model identities and finite configurations.
\end{document}